\documentclass[11pt,letterpaper]{article}

\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{microtype}
\usepackage[skip=0.75\baselineskip,indent=0pt]{parskip}
\usepackage{xcolor}
\definecolor{linkblue}{RGB}{0,56,164}
\usepackage[colorlinks=true,linkcolor=linkblue,citecolor=linkblue,urlcolor=linkblue,bookmarksnumbered=true]{hyperref}
\hypersetup{pdftitle={Quaternionic Projections and the Borsuk Number},pdfauthor={Samuel Korsky}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\R}{\mathbb R}
\newcommand{\HH}{\mathbb H}
\newcommand{\E}{\mathbb E}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\arxivref}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\title{Quaternionic Projections and the Borsuk Number}
\author{Samuel Korsky}
\date{December 18, 2026}

\begin{document}
{\setlength{\parskip}{0pt}\maketitle}

\smallskip

\begin{abstract}
\noindent We construct a compact set in $\R^n$ requiring at least $2^{(\sqrt 2-o(1))\sqrt n}$ parts of strictly smaller diameter. We use the orthogonal projections onto quaternionic lines and bound the measure of a set of unit vectors containing no orthogonal pair.
\end{abstract}

\section{Introduction}
\label{sec:intro}

Let $b(n)$ be the least integer $k$ such that every bounded set of positive diameter in $\R^n$ can be partitioned into $k$ or fewer sets of strictly smaller diameter. The vertices of a regular simplex show that $b(n)\ge n+1$. In 1933, Borsuk~\cite{borsuk} asked whether equality always holds.

\begin{theorem}\label{thm:main}
The Borsuk number satisfies
\[
 \liminf_{n\to\infty} b(n)^{1/\sqrt n}\ge 2^{\sqrt 2}=2.66514\ldots
\]
\end{theorem}

In 1993, Kahn and Kalai~\cite{kahnkalai} disproved Borsuk's conjecture by showing that $b(n)\ge 1.2^{\sqrt n}$ for all sufficiently large $n$. Their construction uses a theorem of Frankl and Wilson~\cite{franklwilson} on families of sets with a forbidden intersection size. Raigorodskii~\cite{raigorodskii} used vectors with coordinates in $\{-1,0,1\}$ to improve the base to $(2/\sqrt 3)^{\sqrt 2}=1.2255\ldots$. More recently, Akhiiarov, Koshelev, Kupavskii and Raigorodskii~\cite{formal} obtained a base of $1.37$ in all sufficiently large dimensions and $1.3839$ along a subsequence.

These bounds all come from finite sets. Our construction gives a compact infinite set and leaves open whether the same bound holds for finite sets. Kalai~\cite[Problem~2.2]{kalai} asked whether restricting to finite sets changes $b(n)$.

Schramm~\cite{schramm} proved that $b(n)\le(\sqrt{3/2}+o(1))^n$, and a recent improvement~\cite{upper} gives $b(n)\le 1.224^n$ for all sufficiently large $n$. Kalai~\cite[Problem~2.1]{kalai} asked whether $b(n)$ grows exponentially in $n$. It is still unknown whether $\log b(n)/\sqrt n$ is unbounded.

For a real unit vector $x$, the matrix $xx^{\mathsf T}$ represents orthogonal projection onto the line through $x$. For unit vectors $x,y$ the squared Euclidean distance between $xx^{\mathsf T}$ and $yy^{\mathsf T}$ is $2(1-(x\cdot y)^2)$, so orthogonal vectors give exactly the pairs at maximum distance. Kalai~\cite[Section~2.3]{kalai} observed that Kahn and Kalai's construction uses these projections for a family of normalized sign vectors. The full family of projections onto lines in $\R^4$ gives a counterexample in dimension nine~\cite{nine}.

In 1974, Witsenhausen~\cite{witsenhausen} asked how large a measurable subset of the unit sphere in $\R^m$ can be if it contains no two orthogonal vectors. Two opposite open caps of angular radius $\pi/4$ give such a set. Ibiapina, Gomes, Pio, Belo and Ferreira~\cite{caps} proved that this example has maximum measure. The caps occupy a fraction $2^{-m/2+o(m)}$ of the sphere. Applying their theorem to the real projections, which lie in dimension $m(m+1)/2$, gives $\liminf_{n\to\infty}b(n)^{1/\sqrt n}\ge 2^{1/\sqrt 2}$.

Passing from real to quaternionic lines doubles the coefficient of $\sqrt n$ in the bound for $\log_2 b(n)$. Write $\HH$ for the quaternions. The projections onto lines in $\HH^m$ lie in real dimension $2m^2-m$. We show that a set of unit vectors in $\HH^m$ containing no orthogonal pair occupies at most a fraction $O(m^2/4^m)$ of the sphere. Thus we need at least $2^{2m-O(\log m)}$ parts in dimension about $2m^2$.

The proof adapts the changes of coordinates of Ibiapina et al.~\cite[Sections~3.3--3.6]{caps}. We apply a linear map to one copy of the set and the inverse adjoint to another, then normalize the vectors. We choose the map so that the product of the two measures is large and projection onto a single line retains, on average, more than half the squared length. This suffices without having to find the sets of largest measure.

\section{Quaternionic projections}
\label{sec:construction}

A quaternion $q=a+b\mathbf i+c\mathbf j+d\mathbf k$ with $a,b,c,d\in\R$ has conjugate $\bar q=a-b\mathbf i-c\mathbf j-d\mathbf k$ and squared norm $|q|^2=q\bar q=a^2+b^2+c^2+d^2$. We use the identities $\overline{pq}=\bar q\bar p$, $|pq|=|p||q|$ and $\operatorname{Re}(pq)=\operatorname{Re}(qp)$.

Write $x^*$ for the conjugate transpose of a column vector $x\in\HH^m$. Thus $x^*y=\sum_{j=1}^m\overline{x_j}y_j$ and $\norm{x}^2=x^*x$. We call $x$ and $y$ orthogonal if $x^*y=0$. Let $\mu$ be uniform probability measure on the unit sphere $S$ of $\HH^m$, viewed as $\R^{4m}$.

\begin{lemma}\label{lem:measure}
If $m\ge3$ and $E\subset S$ is compact and contains no two orthogonal vectors, then $\mu(E)\ll m^2/4^m$.
\end{lemma}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Take $m=\lfloor\sqrt{n/2}\rfloor$. To each $x\in S$ associate $P_x=xx^*$, the orthogonal projection onto $\{xq:q\in\HH\}$. A Hermitian matrix $M=M^*$ is determined by its real diagonal and its entries above the diagonal. These matrices form a real Euclidean space of dimension $m+4\binom m2=2m^2-m\le n$ with squared norm $\norm{M}_F^2=\sum_{i,j}|M_{ij}|^2$.

The identity $\operatorname{Re}(pq)=\operatorname{Re}(qp)$ lets us cyclically permute factors inside the real part of a trace. Since $P_x^2=P_x$ and $\operatorname{tr} P_x=1$, we get
\[
 \norm{P_x-P_y}_F^2=2-2\operatorname{Re}\operatorname{tr}(P_xP_y)=2-2|x^*y|^2.
\]
Thus $X=\{P_x:x\in S\}$ is a compact set of diameter $\sqrt 2$. In any partition of $X$ into sets of smaller diameter, the closure of each part still has diameter less than $\sqrt 2$. Its inverse image in $S$ is compact and contains no orthogonal pair, whether or not the original part was measurable. These inverse images cover $S$, so Lemma~\ref{lem:measure} gives $b(n)\gg4^m/m^2$. The theorem follows since $2m=\sqrt{2n}+O(1)$.
\end{proof}

\section{Sets containing no orthogonal pair}
\label{sec:measure}

For a measurable set $C\subset S$ of positive measure write $\E_C [f]=\mu(C)^{-1}\int_C f\,d\mu$. For a unit vector $z$ put $r_C(z)=\E_C \left[|z^*x|^2\right]$, the mean squared length of the projection onto the line through $z$.

\begin{lemma}\label{lem:average}
Let $E$ be as in Lemma~\ref{lem:measure}, with $\mu(E)>0$. There are compact sets $A,B\subset S$ and a unit vector $z$ such that
\[
 \mu(A)\mu(B)\ge\tfrac12\mu(E)^2,\qquad r_A(z)+r_B(z)>1.
\]
\end{lemma}

\begin{proof}[Proof of Lemma~\ref{lem:measure}]
We may assume $\mu(E)>0$. For fixed $z\in S$ and uniform $x\in S$, the variable $u=|z^*x|^2$ has density
\[
 (2m-1)(2m-2)u(1-u)^{2m-3},\qquad 0<u<1.
\]
Indeed, take $z$ as the first coordinate vector and normalize a standard Gaussian vector in $\R^{4m}$ to obtain $x$. The fraction of its squared length in the first four coordinates has the beta distribution with parameters $2$ and $2m-2$.

Put $k=2m-3$. Applying Jensen's inequality to the convex function $(1-u)^{-k}$ on $C$ gives
\[
 \frac{\mu(C)}{(1-r_C(z))^k}\le\int_C(1-|z^*x|^2)^{-k}\,d\mu(x)
 \le (2m-1)(2m-2)\int_0^1 u\,du\le 2m^2.
\]
Apply this to the two sets in Lemma~\ref{lem:average}. Since the arithmetic mean of $1-r_A(z)$ and $1-r_B(z)$ is less than $1/2$, we obtain
\[
 \frac{\mu(E)}{\sqrt 2}\le\sqrt{\mu(A)\mu(B)}
 \le 2m^2\big((1-r_A(z))(1-r_B(z))\big)^{k/2}
 \le 2m^2\cdot 2^{-k}.\qedhere
\]
\end{proof}

The exponential factor is sharp. By Bessel's inequality, $|x_1|^2+|y_1|^2\le1$ for orthogonal $x,y\in S$. Hence the cap $|x_1|^2>1/2$ contains no orthogonal pair. Its measure is $m/4^{m-1}$ by the density above. Closed caps approach this measure as the threshold decreases to $1/2$.

\section{The change of coordinates}
\label{sec:variation}

\begin{proof}[Proof of Lemma~\ref{lem:average}]
For an invertible quaternionic matrix $T$ put $T\cdot x=Tx/\norm{Tx}$ and $T^{-*}=(T^*)^{-1}$. Since $(Tx)^*(T^{-*}y)=x^*y$, these two maps preserve orthogonality between the two copies of $E$. Consider
\[
 F(T)=\mu(T\cdot E)\,\mu(T^{-*}\cdot E).
\]
We restrict to $T$ of determinant one as a real map on $\R^{4m}$. For measurable $C\subset S$,
\begin{equation}\label{eq:volume}
 \mu(T\cdot C)=\int_C\norm{Tx}^{-4m}\,d\mu(x).
\end{equation}
Indeed, $T$ maps the segments from $0$ to $x/\norm{Tx}$, $x\in C$, onto the unit segments in the directions $T\cdot x$. Equating the two volumes in polar coordinates gives~\eqref{eq:volume}. In particular $F$ is continuous.

Compactness gives $\delta=\min_{v,w\in E}|v^*w|>0$. For independent uniform $x,y\in S$,
\[
 F(T)=\Pr(T^{-1}\cdot x\in E,\ T^*\cdot y\in E)
 \le\Pr\big(\delta\norm{T^{-1}x}\norm{T^*y}\le1\big),
\]
since $(T^{-1}x)^*(T^*y)=x^*y$. As $\norm{T}_F\to\infty$, the largest singular value tends to infinity. The product of all the singular values is one, so the smallest tends to zero. Thus both $\norm{T^{-1}x}$ and $\norm{T^*y}$ tend to infinity in probability. Indeed, each norm is at least the largest singular value of the corresponding map times the absolute value of one real coordinate in a suitable orthonormal basis. Hence $F(T)\to0$.

On the compact set where $F(T)\ge F(I)/2$ choose $T$ maximizing
\[
 F(T)+\varepsilon\norm{T}_F^2,
\]
where $\varepsilon>0$ is so small that the added term is everywhere less than $F(I)/2$. Comparison with $I$ gives $F(T)>F(I)/2$, so all small variations preserving the determinant are allowed. The extra term will give a strict inequality.

Let $A=T\cdot E$ and $B=T^{-*}\cdot E$. For a nonzero traceless Hermitian matrix $H$ replace $T$ by $e^{tH}T$. The determinant is unchanged since the real trace of $H$ is $4\operatorname{tr} H=0$. The two sets become $e^{tH}\cdot A$ and $e^{-tH}\cdot B$. Write
\[
 f_{C,H}(t)=\frac{\mu(e^{tH}\cdot C)}{\mu(C)}.
\]
We have $F(e^{tH}T)=F(T)f_{A,H}(t)f_{B,H}(-t)$. The second derivative of $\norm{e^{tH}T}_F^2$ at zero is $4\norm{HT}_F^2>0$, as one sees by differentiating the squared length of each column. Thus $f_{A,H}(t)f_{B,H}(-t)$ has strictly negative second derivative at zero. Both factors equal one there, so
\begin{equation}\label{eq:second}
 f''_{A,H}(0)+f''_{B,H}(0)<2 f'_{A,H}(0) f'_{B,H}(0).
\end{equation}

Choose $z$ maximizing $r_A(z)+r_B(z)$. In an orthonormal basis with $e_1=z$, put $u=|x_1|^2$ and $r=(\E_A [u]+\E_B [u])/2$. Averaging over the coordinate directions gives $r\ge1/m$. We will show $r>1/2$ by summing~\eqref{eq:second} over matrices that stretch the first coordinate or mix it with one other coordinate.

Put $D=4m$ and $h_H(x)=x^*Hx$. Differentiating~\eqref{eq:volume} at zero gives
\begin{equation}\label{eq:derivatives}
 f'_{C,H}(0)=-D\E_C \left[h_H\right],\qquad
 f''_{C,H}(0)=D\E_C\left[(D+2)h_H^2-2\norm{Hx}^2\right].
\end{equation}
Indeed, $\norm{e^{tH}x}^2=x^*e^{2tH}x$ has first two derivatives $2h_H(x)$ and $4\norm{Hx}^2$ at zero. The derivatives of the integrand are uniformly bounded on the sphere for $t$ near zero.

The matrices we use are
\[
 H_0=e_1e_1^*-I/m,\qquad H_{j,q}=\tfrac12(we_1^*+e_1w^*),\qquad
 w=e_jq,\quad 2\le j\le m,\quad q\in\{1,\mathbf i,\mathbf j,\mathbf k\}.
\]
For $H=H_{j,q}$, the derivative of $|(e_1\cos t+w\sin t)^*x|^2$ at zero is $2h_H(x)$. The choice of $z$ gives $\E_A \left[h_H\right]+\E_B \left[h_H\right]=0$, so the right side of~\eqref{eq:second} is nonpositive. For $H_0$ we have $h_{H_0}=u-1/m$. The mean of the two first derivatives for $H_0$ is $-D(r-1/m)$. Their product is at most the square of this mean, so
\begin{equation}\label{eq:first}
 \sum_H f'_{A,H}(0)f'_{B,H}(0)\le D^2(r-1/m)^2.
\end{equation}

The advantage of summing the second derivatives is that the terms in $u^2$ cancel. For fixed $j>1$, the four numbers $h_{H_{j,q}}(x)=\operatorname{Re}(\overline{x_j}q x_1)$ are the real coordinates of $x_j\overline{x_1}$, so their squares sum to $u|x_j|^2$. Also $\norm{H_{j,q}x}^2=(u+|x_j|^2)/4$. Including $H_0$ gives
\[
 \sum_H h_H(x)^2=(u-1/m)^2+u(1-u)=(1-2/m)u+1/m^2,
\]
\[
 \sum_H\norm{Hx}^2=\norm{H_0x}^2+\sum_{j=2}^m(u+|x_j|^2)
 =\sum_H h_H(x)^2+1+(m-2)u.
\]
Substituting in~\eqref{eq:derivatives} and using $D=4m$ yields
\[
 \sum_H f''_{C,H}(0)=2D(m-2)(\E_C [u]-1/m).
\]
Summing~\eqref{eq:second} and using~\eqref{eq:first}, we obtain
\[
 4D(m-2)(r-1/m)<2D^2(r-1/m)^2.
\]
We already know $r\ge1/m$, and strictness rules out $r=1/m$. Dividing by $2D^2(r-1/m)$ now gives $r>1/m+2(m-2)/D=1/2$, as required.
\end{proof}

\end{document}